\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\supp}{\operatorname{supp}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\arccoth}{\operatorname{arccoth}}
\newcommand{\wh}{\widehat}

\title[Rosen's greedy sequence]{Rosen's greedy sequence: an asymptotic upper bound\\ and rigidity of scaling limits}
\author{Yi Ni}
\address{Carnegie Mellon University}
\email{yini@andrew.cmu.edu}
\urladdr{https://orcid.org/0009-0005-1664-6011}
\date{January 3, 2027}

\begin{document}

\begin{abstract}
Rosen's sequence $0=a_0<1=a_1<a_2<\cdots$ is built greedily: $a_{k+1}$ is the least integer $n$ for which fewer than $n$ pairs $0\le i\le j\le k$, $j\ge1$, satisfy $a_i+a_j\le n$. Let $R(n)$ count such pairs over the whole sequence. Then $R(n)\ge n$, and Erd\H{o}s and Rosen asked whether $R(n)\le(1+o(1))n$. This question remains open. We prove, with a computer-assisted verification in exact integer arithmetic, that $\limsup R(n)/n<8/7$. The argument works with the scaling limits of the sequence, which are atomless measures $\mu$ on $[0,\infty)$ satisfying $\frac12(\mu*\mu)([0,t])\ge t$, with equality on the support of $\mu$. The asymptotic question is equivalent to the statement that every scaling limit is the measure $\sigma$ with density $\sqrt{2/(\pi t)}$. We prove three rigidity theorems for such measures, without computation. A limit equals $\sigma$ if it satisfies a one-sided Fourier bound on one initial interval, if its cumulative function $F$ satisfies $F(x)^2+F(b-x)^2=F(b)^2$ for a single $b>0$ and all $x\in[0,b]$, or if on some interval $(0,T)$ it has a real-analytic density off a set that is locally finite in $(0,T)$ and may accumulate at $0$. We also show that $\mu$ has no positive one-sided square-root rate on the left of any positive point of its support.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}
Put $a_0=0$ and $a_1=1$. Given $a_0<\dots<a_k$ with $k\ge1$, let
\[
R_k(n)=\#\{(i,j):0\le i\le j\le k,\ j\ge1,\ a_i+a_j\le n\},
\]
and let $a_{k+1}$ be the least integer $n$ with $R_k(n)<n$. The sequence begins
\[0,1,3,5,9,13,17,24,31,38,45,\dots\]
and is A390642 in the OEIS \cite{oeis}. Erd\H{o}s \cite[p.~71]{Er77} attributes it to Kenneth Rosen. Write
\[
R(n)=\#\{(i,j):0\le i\le j,\ j\ge1,\ a_i+a_j\le n\}.
\]
By construction $R(n)\ge n$ for every $n\ge0$. Rosen hoped that $R(n)=n+O(n^{1/4+o(1)})$. This would show that the theorem of Erd\H{o}s and Fuchs \cite{EF56} on the error term in such counts, sharpened by Montgomery and Vaughan \cite{MV90}, is essentially best possible for an explicit greedy sequence. (A non-explicit sequence with error $O(n^{1/4}\log n)$ was constructed by Ruzsa \cite{Ru97}, improved to $O(n^{1/4}\sqrt{\log n})$ by Yang and Zhao \cite{YZ}, for ordered pairs.) Erd\H{o}s wrote that he and Rosen could not even prove that $R(n)\le n+o(n)$. Both questions are listed as Problem 954 in Bloom's collection \cite{Bl954}, and both are open.

This paper concerns the weaker question, whether $R(n)/n\to1$. While this question remains open, we improve the known upper bound on $\limsup R(n)/n$ and establish structural restrictions on any potential counterexample.

\subsection{An upper bound}

\begin{theorem}\label{thm:main}
We have
\[
\liminf_{n\to\infty}\frac{R(n)}n=1
\qquad\text{and}\qquad
\limsup_{n\to\infty}\frac{R(n)}n\le 1.142857142<\frac87 .
\]
\end{theorem}

The lower limit is elementary and known. The upper limit is computer-assisted. Its analytic part reduces the claim to finitely many inequalities on boxes in two or three real parameters, and these are checked in integer arithmetic with outward rounding (Section~\ref{sec:cert}). The value $8/7$ has no special significance. It is a convenient number reached by the method.

Bounds for this problem have been posted in quick succession in recent weeks. Dominik-O22 \cite{Dom} proved $R(n)\le1.95n$ for large $n$, and Lopez \cite{Lop} proved $R(n)\le\sqrt2\,n$ for all $n$. OpenAI Codex and Davis \cite{Davis} proved $R(n)\le\frac54n$ for all $n$ and $\limsup R(n)/n\le1.247$. The repository \cite{yag} then gave $R(n)/n<233333/200000=1.166665$ for every $n\ge1$ other than $n=6$, where $R(6)/6=7/6$. Lean formalizations of these bounds have been posted. In the other direction, Martini \cite{Mar} proved in Lean that $R(n)-n\ge10^{-8}n^{1/4}$ for infinitely many $n$. Unlike the uniform bounds above, Theorem~\ref{thm:main} is purely asymptotic.

The proof also gives bounds on the sequence itself. Let $A(t)=\#\{i\ge1:a_i\le t\}$.

\begin{theorem}\label{thm:count}
We have
\[
1.449\le\liminf_{t\to\infty}\frac{A(t)}{\sqrt t}\le\limsup_{t\to\infty}\frac{A(t)}{\sqrt t}\le1.8147,
\qquad \limsup_{k\to\infty}\frac{a_{k+1}}{a_k}\le\Big(\frac{1.8147}{1.449}\Big)^2<1.569 .
\]
Moreover, for every fixed $\varepsilon\in(0,1)$,
\[
\limsup_{x\to\infty}\ \sup_{\varepsilon x\le h\le x}\frac{A(x+h)-A(x)}{\sqrt h}\le1.137 .
\]
\end{theorem}

If $R(n)\sim n$, then $A(t)/\sqrt t\to\sqrt{8/\pi}=1.5957\ldots$ and $a_{k+1}/a_k\to1$.

\subsection{Scaling limits and rigidity}

Consider the measures
\begin{equation}\label{eq:muX}
\mu_X=X^{-1/2}\sum_{i\ge1}\delta_{a_i/X}\qquad(X>0).
\end{equation}
Every sequence $X_j\to\infty$ has a subsequence along which $\mu_{X_j}$ converges vaguely on $[0,\infty)$. We call the limits \emph{scaling limits}. They have been used in this problem before \cite{cont,pr152330}. For a locally finite measure $\mu$ on $[0,\infty)$ write
\[
F(t)=\mu([0,t]),\qquad H(t)=\tfrac12(\mu*\mu)([0,t]),\qquad S=\supp\mu .
\]

\begin{definition}\label{def:adm}
A positive, locally finite, atomless measure $\mu$ on $[0,\infty)$ is \emph{admissible} if
\begin{equation}\label{eq:adm}
F(t)\le2\sqrt t,\qquad H(t)\ge t\quad(t\ge0),\qquad H(y)=y\quad(y\in S).
\end{equation}
\end{definition}

Scaling limits are admissible (Proposition~\ref{prop:limits}). The measure
\[
\sigma(dt)=\sqrt{\tfrac2\pi}\;t^{-1/2}\dd t
\]
is admissible, since $\sigma*\sigma=2\dd t$ on $[0,\infty)$ by the Beta integral. We call it the \emph{standard} measure. The statement $R(n)/n\to1$ holds if and only if every scaling limit is standard (Proposition~\ref{prop:equiv}). Theorem~\ref{thm:main} follows from the bound $H(t)\le1.142857142\,t$, which we prove for every admissible measure.

It is known \cite{cont} (see also the notes \cite{L2S}) that if $H(t)=t$ on some interval $[0,b]$, $b>0$, then $\mu=\sigma$. Consequently the support of a nonstandard admissible measure has gaps (bounded components of the complement of $S$) arbitrarily close to $0$, and no argument can begin with ``the first gap''. The next theorem gives three further criteria. Write
\[
\eta_b=(\mu-\sigma)|_{[0,b]},\qquad \wh{\eta_b}(\xi)=\int_{[0,b]} e^{-i\xi t}\dd\eta_b(t).
\]
We say that $\mu$ is \emph{analytic at} $x>0$ if it has a real-analytic density on a neighbourhood of $x$. Let $E(\mu)$ be the set of $x>0$ at which $\mu$ is not analytic.

\begin{theorem}\label{thm:rigid}
Let $\mu$ be admissible. Each of the following conditions implies $\mu=\sigma$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \textup{(Fourier bound on one interval.)} For some $b>0$, either
\[
\sup_{\xi\ne0}|\xi|^{1/2}\,|\wh{\eta_b}(\xi)|\le2,
\]
or $\wh{\eta_b}\in L^3(\R)$ and $\Re\wh{\eta_b}(\xi)\ge-2|\xi|^{-1/2}$ for almost every $\xi$.
\item \textup{(One circular section.)} For some $b>0$,
\begin{equation}\label{eq:disc}
F(x)^2+F(b-x)^2=F(b)^2\qquad(0\le x\le b).
\end{equation}
\item \textup{(Analyticity off a locally finite set.)} For some $T>0$, the set $E(\mu)\cap[\varepsilon,T-\varepsilon]$ is finite for every $\varepsilon>0$.
\end{enumerate}
\end{theorem}

None of these conditions assumes that $\mu$ has a density, except where (c) says so off $E(\mu)$, and none excludes gaps in advance. In (c) the set $E(\mu)$, which contains the right endpoints of all gaps, may accumulate at $0$, so densities with infinitely many analytic pieces and infinitely many gaps near the origin are covered, whatever the behaviour of the density at the endpoints of the gaps. In terms of a hypothetical nonstandard scaling limit, Theorem~\ref{thm:rigid} says that (a) fails on \emph{every} initial interval, that (b) fails at \emph{every} $b$, and that in \emph{every} interval $(0,T)$ the non-analytic points have an accumulation point.

Condition (b) has a geometric meaning. Order the mass of $\mu$ from left to right and let $X(u)=\inf\{x:F(x)\ge u\}$. The pairs counted by $2H(b)$ form the region $\{u,v\ge0:X(u)+X(v)\le b\}$, and \eqref{eq:disc} says that this region is a quarter disc. For $\sigma$ it is a quarter disc for every $b$.

The atomlessness in Definition~\ref{def:adm} matters. The measure $\nu=\sqrt2(\sqrt q-1)\sum_{k\in\mathbb Z}q^{k/2}\delta_{q^k}$ with $q\ge9/4$ has atoms, and it satisfies both $H(t)\ge t$ for all $t$ and $H(y)=y$ on its support. These examples are due to users of the Left to Solve site \cite{L2S}. They violate the first inequality in \eqref{eq:adm}, since $F(q^k)=\sqrt{2q}\,q^{k/2}$. For atomless measures that inequality follows from the other two conditions: $H\le F^2/2$ gives $F(t)\ge\sqrt{2t}$, hence $P(u)\ge F(u)u^{-1/2}\ge\sqrt2$ for the potential $P$ of Section~\ref{sec:rows}, and the proofs of Lemmas~\ref{lem:rows}(i) and~\ref{lem:global}(ii) with $L=\sqrt2$ give $F(t)\le2\sqrt t$.

\subsection{Behaviour to the left of a support point}
For $y\in S$, $y>0$, put $U_y(s)=F(y)-F(y-s)$, $0\le s\le y$. Our estimates give $U_y(s)\le1.137\sqrt s$ for $s\le y/2$. The next result shows that this cannot be close to sharp at two neighbouring scales, and that no square-root asymptotics are possible.

\begin{theorem}\label{thm:left}
Let $\mu$ be admissible and $y\in S$, $y>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $0<h\le y/4$, then $\min\{U_y(h)/\sqrt h,\ U_y(2h)/\sqrt{2h}\}<1.076$.
\item Let $c=\liminf_{s\downarrow0}U_y(s)/\sqrt s$ and $C=\limsup_{s\downarrow0}U_y(s)/\sqrt s$. If $c>0$, then
\[
C\ \ge\ c\,\coth\Big(\frac{2}{r_*c}\Big)>c,\qquad
r_*=\frac{8/\pi+1.449\cdot1.8147}{1.449+1.8147}=1.5859\ldots .
\]
In particular $c<0.978$, and $U_y(s)\sim c\sqrt s$ with $c>0$ is impossible.
\end{enumerate}
\end{theorem}

The numerical constants here depend on the computer-assisted Proposition~\ref{prop:const}. The qualitative statement $C>c$ does not: the elementary bounds $\sqrt{2t}\le F(t)\le2\sqrt t$ give the same inequality with a smaller constant in place of $r_*$.

\subsection{Ideas of the proofs}
Two consequences of \eqref{eq:adm} are used throughout. If $y\in S$, then
\begin{equation}\label{eq:contact}
H(y)-H(y-s)\le s\qquad(0\le s\le y),
\end{equation}
because $H(y)=y$ and $H(y-s)\ge y-s$. So only a limited number of pairs can have sums just below a support point. On the other hand, the lower bound $H(t)\ge t$ forces many pairs at every earlier cutoff.

For Theorem~\ref{thm:main} we first bound from below the potential $P(u)=\int_{[0,u)}(u-v)^{-1/2}\dd\mu(v)$. A lower bound for $P$ gives, through \eqref{eq:contact}, an upper bound for the mass of an arbitrary set of ``rows'' $t\in(y/2,y]$ in terms of the number of pairs they carry (Lemma~\ref{lem:rows}), and this in turn improves the lower bound for $P$. We iterate this step. The peak of $H(x)/x$ inside a gap is then estimated by looking at the same rows at two cutoffs at once: if the rows gain many pairs between the last support point $y$ and $x$, they must already have carried many pairs at an earlier cutoff $y-h$. A lower bound for a discrete form of this potential, and the use of arbitrary subsets of rows, of piecewise estimates and of an earlier cutoff, come from \cite{yag}. The short-window count comes from \cite{DavisNotes,Davis}. What is new here is the use of these estimates for scaling limits, where they can be iterated, the joint estimate of the potential and of the missing pairs of the same row (Section~\ref{sec:joint}), and a cutoff that depends on the configuration, combined with the position constraint in Section~\ref{sec:peak}.

Part (a) of Theorem~\ref{thm:rigid} comes from pairing the backward difference quotient of $H(t)-t$ with $\mu-\sigma$. On the support it has a favourable sign. On the Fourier side it becomes a cubic integral. That this cubic term is the obstacle had been noted in \cite{L2S,obst}. Part (b) compares an energy bound coming from \eqref{eq:contact} with a Hardy inequality and with all the lower bounds $H(t)\ge t$, integrated against a suitable positive measure. Part (c) uses a collision of two gap endpoints, one fixed and one tending to $0$.

\subsection*{Conventions} All measures are extended by zero to the negative half-line, and $F(t)=H(t)=0$ for $t<0$. We write $x_+=\max(x,0)$. ``Mass'' of a set of pairs refers to $\mu\otimes\mu$, and ``unordered'' mass to half of the symmetric ordered mass. The diagonal is null because $\mu$ has no atoms.

\section{Scaling limits}\label{sec:limits}

The facts in this section are essentially known \cite{cont,DavisNotes,Davis,Lop,pr152330}. Proposition~\ref{prop:limits} has been proved in Lean \cite{pr192713}, under a square-root bound on intervals with a larger constant. We include proofs because everything later depends on them.

\begin{lemma}\label{lem:discrete}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The sequence is well defined, $R(n)\ge n$ for all $n\ge0$, and $R(a_k)=a_k$ for all $k\ge0$.
\item $A(t)\le2\sqrt t$ for $t\ge0$.
\item If $x\ge h>0$, then $A(x+h)-A(x)\le1+\sqrt{2h}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A finite prefix has boundedly many pairs, so $a_{k+1}$ exists. Since $R_1(1)=1$, we may assume inductively that $R_k(a_k)=a_k$. Let $z=a_{k+1}$. For $n<a_k$ the minimality of $a_k$ gives $R_k(n)\ge R_{k-1}(n)\ge n$ (if $k=1$, then $n=0$ and this is trivial), so $z>a_k$. By minimality $R_k(n)\ge n$ for $a_k\le n<z$, so $z-1\le R_k(z-1)\le R_k(z)<z$ and $R_k(z)=z-1$. Adding $z$ to the prefix creates exactly one pair with sum at most $z$, namely $(0,k+1)$. Hence $R_{k+1}(z)=z$. Later terms do not change these values, so $R(n)=R_k(n)\ge n$ for $a_k\le n<a_{k+1}$ and $R(a_k)=a_k$.

(ii) Put $T_i=i(i+1)/2$. The prefix $a_0,\dots,a_{i-1}$ has $T_i-1$ admissible pairs, so $a_i\le T_i$ by induction. We claim that
\begin{equation}\label{eq:tri}
a_k-a_{k-h}\ge T_h\qquad\text{for integers }0\le h\le(k+1)/2 .
\end{equation}
Assume this for smaller values of $h$. For $0\le j\le t<h$ the sum $a_{k-t}+a_j$ exceeds $a_{k-h}$, and it is at most $a_k$ because $a_j\le a_t\le T_t\le a_k-a_{k-t}$. Since $t<k-t$, these $T_h$ index pairs are distinct. By (i), $a_k-a_{k-h}=R(a_k)-R(a_{k-h})\ge T_h$. Taking $k=i+j$ and $h=i\le j$ in \eqref{eq:tri} gives $a_{i+j}\ge a_i+a_j$. Therefore all pairs $i\le j$ with $i+j\le k$, $j\ge1$, are counted by $R(a_k)=a_k$, and $a_k\ge\lfloor(k+2)^2/4\rfloor-1\ge k^2/4$ for $k\ge1$.

(iii) Let $b_1<\dots<b_m=a_k$ be the terms in $(x,x+h]$, with $m\ge1$. We show $a_k-b_{m-r}\ge T_r$ for $0\le r\le m-1$ by induction on $r$. For $0\le j\le t<r$ we have $a_j\le T_t\le a_k-b_{m-t}<h\le x$. Hence $a_j$ is smaller than every $b_i$, the sums $b_{m-t}+a_j$ lie in $(b_{m-r},a_k]$, and the corresponding index pairs are distinct. Now use (i) as before. With $r=m-1$ we get $(m-1)^2/2\le T_{m-1}<h$.
\end{proof}

\begin{proposition}\label{prop:limits}
Every sequence $X_j\to\infty$ has a subsequence along which $\mu_{X_j}$ converges vaguely to a measure $\mu$. Every such limit is admissible, and along the subsequence
\[
X_j^{-1/2}A(X_jt)\to F(t),\qquad X_j^{-1}R(\lfloor X_jt\rfloor)\to H(t)
\]
uniformly for $t$ in compact subsets of $[0,\infty)$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:discrete}(ii) gives $\mu_X([0,t])\le2\sqrt t$, so vague subsequential limits exist, and the limit gives mass at most $2\sqrt h$ to $[0,h)$. At a point $x>0$, Lemma~\ref{lem:discrete}(iii) shows that an open interval of length $h<x/2$ around $x$ has limiting mass at most $\sqrt{2h}$. Letting $h\downarrow0$, we see that $\mu$ has no atoms. Then $\mu_{X_j}([0,t])\to F(t)$ for each $t$, and uniformly on compact sets because the functions are monotone and the limit is continuous. In particular $F(t)\le2\sqrt t$.

Counting ordered pairs of positive terms and correcting for the diagonal and for the pairs with $0$ gives
\[
R(n)=\tfrac12\#\{(i,j):i,j\ge1,\ a_i+a_j\le n\}+A(n)+\tfrac12A(n/2).
\]
The last two terms are $O(\sqrt n)$. The product measures $\mu_{X_j}\otimes\mu_{X_j}$ converge vaguely to $\mu\otimes\mu$, and the line $u+v=t$ is $\mu\otimes\mu$-null since $\mu$ has no atoms. So $X_j^{-1}R(\lfloor X_jt\rfloor)\to H(t)$ pointwise, and then locally uniformly by monotonicity and continuity. From $R(n)\ge n$ we get $H(t)\ge t$. If $y\in S$, then for all large $j$ in the subsequence we can choose terms $a_{i_j}$ with $a_{i_j}/X_j\to y$ (for $y=0$ there is nothing to prove). Since $R(a_{i_j})=a_{i_j}$, uniform convergence gives $H(y)=y$.
\end{proof}

We collect elementary properties of an admissible $\mu$. Since $t\le H(t)\le F(t)^2/2$,
\begin{equation}\label{eq:crude}
\sqrt{2t}\le F(t)\le2\sqrt t .
\end{equation}
So $S$ is unbounded and $0\in S$ is an accumulation point of $S$. For $x>0$ the number $\max(S\cap[0,x])$ is positive. If $(a,b)$ is a bounded component of $[0,\infty)\setminus S$, we call it a \emph{gap}. Then $a,b\in S$, $a>0$ and $F(a)=F(b)$, hence $b\le2a$ by \eqref{eq:crude}. For $\lambda>0$ the dilated measure $\mu_\lambda(E)=\lambda^{-1/2}\mu(\lambda E)$ is again admissible, with cumulative functions $\lambda^{-1/2}F(\lambda t)$ and $\lambda^{-1}H(\lambda t)$. We use this \emph{scaling invariance} freely.

\begin{proposition}\label{prop:equiv}
$R(n)/n\to1$ if and only if every scaling limit equals $\sigma$. In this case $A(t)\sim\sqrt{8t/\pi}$.
\end{proposition}

\begin{proof}
If $R(n)/n\to1$, every scaling limit satisfies $H(t)=t$ for all $t$, so its Laplace transform satisfies $\big(\int e^{-st}\dd\mu(t)\big)^2=2/s$ for $s>0$. The transform is positive, hence equal to that of $\sigma$, and $\mu=\sigma$. Conversely, if $R(n_j)/n_j\ge1+\varepsilon$ along a sequence, take $X_j=n_j$ and a scaling limit along a subsequence. It has $H(1)\ge1+\varepsilon$ and is not $\sigma$. The last statement follows from $F(1)=\sigma([0,1])=\sqrt{8/\pi}$ for all scaling limits.
\end{proof}

\section{Rows, windows and potentials}\label{sec:rows}

From here to Section~\ref{sec:cert}, $\mu$ is admissible. Define
\[
P(u)=\int_{[0,u)}(u-v)^{-1/2}\dd\mu(v)\in(0,\infty]\qquad(u>0).
\]
In this section suppose that, for some constant $L>0$,
\begin{equation}\label{eq:Phyp}
P(u)\ge2/L\qquad\text{for all }u>0 .
\end{equation}

\begin{lemma}\label{lem:rows}
Assume \eqref{eq:Phyp}. Let $y\in S$, $y>0$, and write $z(t)=F(y-t)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item For every Borel set $E\subset(y/2,y]$,
\begin{equation}\label{eq:rows}
\mu(E)\le L\,\Big(\int_Ez\dd\mu\Big)^{1/2}.
\end{equation}
\item If $e:[0,\infty)\to[0,\infty)$ is continuous, nonincreasing, convex and compactly supported, then
\begin{equation}\label{eq:convex}
\int_{(y/2,y]}e(z(t))\dd\mu(t)\le\frac{L^2}2\int_0^\infty e(z)\dd z .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $C=\int_Ez\dd\mu$. This is the mass of the set of pairs $(t,v)$ with $t\in E$ and $0\le v\le y-t$. In such a pair $v<y/2<t$, so each unordered pair occurs once. Put $r=y-t-v\ge0$. Pairs with $r<s$ have sum in $(y-s,y]$, so by \eqref{eq:contact} their mass is at most $s$, and also at most $C$. Integrating over the level sets of $r^{-1/2}$,
\[
\int_EP(y-t)\dd\mu(t)=\int_0^\infty\operatorname{mass}\{r<\lambda^{-2}\}\dd\lambda\le\int_0^\infty\min(C,\lambda^{-2})\dd\lambda=2\sqrt C .
\]
The point $t=y$ has no mass. By \eqref{eq:Phyp} the left side is at least $2\mu(E)/L$.

(ii) For $a\ge0$ apply (i) to $E=\{t\in(y/2,y]:z(t)<a\}$. With $C=\int_Ez\dd\mu$,
\[
\int_{(y/2,y]}(a-z)_+\dd\mu=a\mu(E)-C\le aL\sqrt C-C\le\frac{L^2a^2}4=\frac{L^2}2\int_0^\infty(a-z)_+\dd z .
\]
A piecewise linear function of the type in (ii) is a finite combination of functions $(a-z)_+$ with nonnegative coefficients. The general case follows by uniform approximation on a bounded interval.
\end{proof}

\begin{lemma}\label{lem:global}
Assume \eqref{eq:Phyp}, and let $B\in[\sqrt{2+L^2},2)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $F(x+h)-F(x)\le L\sqrt h$ whenever $x\ge h\ge0$.
\item $F(t)\le B\sqrt t$ for all $t\ge0$.
\item If $k\ge0$ and an initial segment $[0,y]$ with $y\le1$ has mass $k$, then the unordered pairs from $[0,y]$ with sum at most $1$ have mass at most $\frac{k^2}2-\big(k-\frac B{\sqrt2}\big)_+^2$.
\item $F(t)\ge\big(\sqrt2B-\sqrt{B^2-2}\big)\sqrt t$ for all $t\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We may assume $h>0$ and that $(x,x+h]$ has positive mass. Let $y=\max(S\cap(x,x+h])$. This exists, since $x$ itself has no mass. Since $y-x\le h\le x$, the set $E=(x,y]$ lies in $(y/2,y]$ up to a null set. Pairs $(t,v)$ with $t\in E$, $v\le y-t$ have sums in $(x,y]$, so $\int_Ez\dd\mu\le H(y)-H(x)\le y-x\le h$. Use \eqref{eq:rows}.

(ii) Replacing $t$ by $\max(S\cap[0,t])$, we may assume $t=y\in S$. Let $p=F(y/2)$ and $O=y-p^2/2$. All pairs from $[0,y/2]$ have sum at most $y$, and $H(y)=y$, so $O=\int_{(y/2,y]}z\dd\mu$. By \eqref{eq:rows} and Cauchy's inequality,
\[
F(y)\le p+L\sqrt O=\sqrt2\cdot\frac p{\sqrt2}+L\sqrt O\le\sqrt{2+L^2}\,\sqrt y .
\]

(iii) Parametrize the mass of $[0,y]$ by its rank $i=F(s)\in[0,k]$. Ranks are distributed according to Lebesgue measure. By (ii) the point of rank $i$ is at least $i^2/B^2$. So if two points have sum at most $1$, their ranks satisfy $i^2+j^2\le B^2$, hence $i+j\le\sqrt2B$. In the square $[0,k]^2$ the region $i+j>\sqrt2B$ is, for $k>B/\sqrt2$, a right triangle with legs $2k-\sqrt2B\le k$ (recall $k\le B$) and area $2(k-B/\sqrt2)^2$. Halve the area of the complement.

(iv) Let $t=1$ and $k=F(1)\ge\sqrt2>B/\sqrt2$. By (iii) and $H(1)\ge1$,
\[
1\le\frac{k^2}2-\Big(k-\frac B{\sqrt2}\Big)^2,\quad\text{that is,}\quad k^2-2\sqrt2Bk+B^2+2\le0 .
\]
So $k$ is at least the smaller root.
\end{proof}

\begin{lemma}\label{lem:start}
Every admissible measure satisfies \eqref{eq:Phyp} with $L=1.32$.
\end{lemma}

\begin{proof}
By scaling take $u=1$. Let $m=F(1)\in[\sqrt2,2]$ and let $V,W$ be independent with law $\mu|_{[0,1]}/m$. Since $H(s)\le F(s)^2/2\le2s$, we have $\Pr(V+W\le s)\le2H(s)/m^2\le4s/m^2$. So $V+W$ stochastically dominates the uniform distribution on $[0,m^2/4]$. By symmetry, convexity and monotonicity,
\[
P(1)=m\,\mathbb E(1-V)^{-1/2}\ge m\,\mathbb E\Big(1-\frac{V+W}2\Big)^{-1/2}\ge\frac4m\int_0^{m^2/4}\Big(1-\frac s2\Big)^{-1/2}ds=\frac{2m}{1+\sqrt{1-m^2/8}} .
\]
The right side increases with $m$, and at $m=\sqrt2$ it equals $2\sqrt2/(1+\sqrt{3/4})>2/1.32$.
\end{proof}

\section{Improving the constants}\label{sec:boot}

Call $(L,B,\rho)$ \emph{valid} if every admissible measure satisfies \eqref{eq:Phyp} and $\rho\sqrt t\le F(t)\le B\sqrt t$ for all $t$, with $\sqrt{2+L^2}\le B<2$. We now describe two steps. One replaces $L$ by a smaller number and the other replaces $\rho$ by a larger number. Each reduces to an inequality in the three parameters $(y,k,p)$ below.

\subsection{Parameters}\label{sec:params}
Fix $\alpha\in(1/2,1)$ and put
\[
y=\max(S\cap[0,\alpha]),\quad k=F(\alpha)=F(y),\quad p=F(y/2),\quad n=k-p,\quad O=y-\frac{p^2}2,\quad d=\sqrt{1-y}.
\]
There is no mass in $(y,\alpha]$. By Lemmas~\ref{lem:rows} and \ref{lem:global},
\begin{equation}\label{eq:range}
0<y\le\alpha,\quad \rho\sqrt\alpha\le k\le B\sqrt y,\quad \rho\sqrt{y/2}\le p\le\min\big(k,B\sqrt{y/2}\big),\quad O\ge0,\quad n^2\le L^2O .
\end{equation}
For $t\in(y/2,y]$ let $u=y-t$ and $z=F(u)$. Then $\int_{(y/2,y]}z\dd\mu=O$ and $u\le(z/\rho)^2$. Let $M$ be the mass of unordered pairs from $[0,y]$ with sum greater than $1$. By Lemma~\ref{lem:global}(iii), $M\ge(k-B/\sqrt2)_+^2$. Two points of $(\alpha,1]$ have sum greater than $1$, and a point $t>\alpha$ can only have partners at most $1-t<1-\alpha<\alpha$. Since $H(1)\ge1$, we get
\begin{equation}\label{eq:late}
\int_{(\alpha,1]}F(1-t)\dd\mu(t)\ge1-\frac{k^2}2+M .
\end{equation}

\subsection{The potential: separate estimates}\label{sec:sep}
We bound the contributions to $P(1)$ of the three ranges $[0,y/2]$, $(y/2,y]$ and $(\alpha,1]$.

\emph{Early range.} The point of rank $i$ is at least $i^2/B^2$, so the contribution is at least
\[
I=\int_0^p\big(1-(i/B)^2\big)^{-1/2}\dd i=B\arcsin(p/B).
\]

\emph{Middle range.} Here $1-t=d^2+u\le d^2+(z/\rho)^2$, so $(1-t)^{-1/2}\ge d^{-1}g(z/(\rho d))$ with $g(x)=(1+x^2)^{-1/2}$. Put
\[
e(x)=(1.086-0.382x-g(x))_+ .
\]
On $[0,0.6]$ we have $g''(x)=(2x^2-1)(1+x^2)^{-5/2}<0$, and $e=0$ on $[0.6,\infty)$. Hence $e$ is convex and nonincreasing. Also $\int_0^\infty e<0.0141$. (The last two facts are checked in rational arithmetic.) By \eqref{eq:convex}, and since $1-t\le1-y/2$, the contribution is at least
\begin{equation}\label{eq:J}
J=\max\bigg\{\frac n{\sqrt{1-y/2}},\ \ \frac{1.086\,n}d-\frac{0.382\,O}{\rho d^2}-\frac{L^2\rho}2\cdot0.0141\bigg\}.
\end{equation}

\emph{Late range.} For $t\in(\alpha,1]$ we have $F(1-t)\le W(1-t)^{-1/2}$, where $W=B(1-\alpha)$. If $y/2\ge1-\alpha$ we may take $W=\min\{B(1-\alpha),p\sqrt{1-\alpha}\}$ instead. By \eqref{eq:late} the contribution is at least $(1-k^2/2+M)_+/W$.

Therefore
\begin{equation}\label{eq:sep}
P(1)\ge I+J+\frac1W\Big(1-\frac{k^2}2+\Big(k-\frac B{\sqrt2}\Big)_+^2\Big)_+ .
\end{equation}

\subsection{The potential: joint estimate}\label{sec:joint}
A row $t\in(y/2,y]$ with few partners at $y$ has a large potential at $1$ or still misses many partners at $1$. To exploit this, assume $k>Bd$ and put
\[
Q=\frac kB,\qquad G=Q^2-d^2>0,\qquad z_0=\rho\sqrt G,\qquad s(v)=\sqrt{d^2+Gv^2}.
\]
Since $1-t\le s(z/z_0)^2$, the row has potential at least $1/s(z/z_0)$, and it misses at least $(k-Bs(z/z_0))_+$ of the mass of $[0,y]$ as partners at cutoff $1$. Summed over the middle rows, the missing mass is at most $2M$, because an unordered pair is counted at most twice.

Let $0\le\lambda\le1/W$. The late range contributes at least $\lambda(1-k^2/2+M)$. Put
\[
T(v)=\frac1{s(v)}+\frac\lambda2\big(k-Bs(v)\big)_+,\qquad h_0=\frac{\lambda B}2 .
\]
Then
\begin{equation}\label{eq:joint0}
P(1)\ge I+\lambda\Big(1-\frac{k^2}2\Big)+\int_{(y/2,y]}T(z/z_0)\dd\mu .
\end{equation}

\begin{lemma}\label{lem:chord}
Let $0\le\theta<1$, $0\le A\le1/Q$ and $S_0\ge0$ satisfy
\begin{gather}
2\theta^2G\le d^2+h_0d^2(d^2+\theta^2G),\label{eq:conc}\\
S_0\le\frac{(1+\theta)G}{Q+s(\theta)}\Big(\frac1{Qs(\theta)}+h_0\Big),\qquad
S_0\le\frac GQ\Big(\frac1{Q^2}+h_0\Big),\qquad S_0\,\rho d^2\ge0.385\,z_0.\label{eq:slopes}
\end{gather}
Then $T(v)\ge A+S_0(1-v)$ for $v\ge\theta$, and $\psi(v)=(A+S_0(1-v)-T(v))_+$ is nonincreasing, convex, and zero on $[\theta,\infty)$. Consequently
\begin{equation}\label{eq:joint}
P(1)\ge I+\lambda\Big(1-\frac{k^2}2\Big)+(A+S_0)n-\frac{S_0}{z_0}O-\frac{L^2z_0}2\int_0^\theta\psi(v)\dd v .
\end{equation}
\end{lemma}

\begin{proof}
Note that $s(1)=Q$, so $T(1)=1/Q$. On $[0,1]$ we have $T=1/s+h_0(Q-s)$. Since $s'=Gv/s$ and $s''=Gd^2/s^3$, the sign of $T''(v)$ is that of
\[
2Gv^2-d^2-h_0d^2(d^2+Gv^2).
\]
This expression is affine in $v^2$ and negative at $v=0$, so it changes sign at most once. By \eqref{eq:conc}, $T$ is concave on $[0,\theta]$. Let $\Delta(v)=T(v)-A-S_0(1-v)$. The first two bounds in \eqref{eq:slopes} are $(T(\theta)-T(1))/(1-\theta)$ and $-T'(1-)$. So $\Delta(\theta)\ge0$, $\Delta(1)\ge0$ and $\Delta'(1-)\le0$. On $[\theta,1]$ the function $\Delta$ is concave and then convex (one part may be absent). On the convex part $\Delta'\le\Delta'(1-)\le0$, so the minimum there is at $v=1$. On the concave part the minimum is at an endpoint. Hence $\Delta\ge0$ on $[\theta,1]$. For $v\ge1$, $T=1/s$ and $1/s(v)=d^{-1}g(vz_0/(\rho d))$. Since $\sup|g'|=2/(3\sqrt3)<0.385$, the third condition gives $T'\ge-S_0$, so $\Delta\ge0$ there as well.

On $[0,\theta]$ the function $-\Delta$ is convex and is nonpositive at $\theta$, so $\psi$ is convex on $[0,\theta]$ with $\psi(\theta)=0$. Extended by zero it is convex and nonincreasing. Finally, $T\ge A+S_0(1-v)-\psi(v)$ in \eqref{eq:joint0}, $\int z\dd\mu=O$, and \eqref{eq:convex} applied to $z\mapsto\psi(z/z_0)$ give \eqref{eq:joint}.
\end{proof}

\emph{Conclusion for $L$.} If for all $(y,k,p)$ satisfying \eqref{eq:range} at least one of \eqref{eq:sep}, \eqref{eq:joint} (for some admissible $\lambda,\theta,A,S_0$) gives $P(1)\ge2/L'$, then by scaling \eqref{eq:Phyp} holds with $L'$ in place of $L$.

\subsection{The counting function}\label{sec:floor}
For $t\in(\alpha,1]$ we have $F(1-t)\le W_F$, where $W_F=B\sqrt{1-\alpha}$, or $W_F=\min(B\sqrt{1-\alpha},p)$ if $y/2\ge1-\alpha$. By \eqref{eq:late},
\[
F(1)\ge k+\frac{(1-k^2/2+M)_+}{W_F}.
\]
So to prove $F(1)\ge\rho'$ it is enough to show, when $k<\rho'$, that
\begin{equation}\label{eq:need}
M\ge W_F(\rho'-k)+\frac{k^2}2-1 .
\end{equation}
One lower bound is $M\ge(k-B/\sqrt2)_+^2$. For another, assume $G>0$ and let $\ell(v)=(k-Bs(v))_+$. Since $s$ is convex, $\ell$ is concave on $[0,1]$, and it vanishes for $v\ge1$. Let $0\le\theta<1$ and $0\le S_0\le\ell(\theta)/(1-\theta)$. Then $\ell(v)\ge S_0(1-v)$ for $v\ge\theta$, and $\psi(v)=(S_0(1-v)-\ell(v))_+$ is nonincreasing, convex, and zero on $[\theta,\infty)$. As before,
\begin{equation}\label{eq:M2}
2M\ge\int_{(y/2,y]}\ell(z/z_0)\dd\mu\ge S_0\Big(n-\frac O{z_0}\Big)-\frac{L^2z_0}2\int_0^\theta\psi(v)\dd v .
\end{equation}

\begin{proposition}[computer-assisted]\label{prop:const}
The triple $(L,B,\rho)=(1.137,\,1.8147,\,1.449)$ is valid.
\end{proposition}

\begin{proof}
Start from Lemma~\ref{lem:start} and carry out the 15 steps in Table~\ref{tab:boot} in order. In each step $B$ is an upper approximation of $\sqrt{2+L^2}$ for the current $L$. In the first nine steps $\rho$ is a lower approximation of $\sqrt2B-\sqrt{B^2-2}$, which is allowed by Lemma~\ref{lem:global}(iv). In step 10 the input $\rho=1.4284$ has the same justification. Steps of type $L$ use Sections~\ref{sec:sep} and~\ref{sec:joint} with $\alpha=0.765$. Steps of type $\rho$ use Section~\ref{sec:floor} with $\alpha=0.759$. Section~\ref{sec:cert} describes how each step is verified on the whole parameter range. At the end, $2+1.137^2<1.8147^2$.
\end{proof}

\begin{table}[t]
\caption{The bootstrap. Each row uses the constants obtained in the rows above it. ``Boxes'' counts all boxes visited, including subdivided ones.}\label{tab:boot}
\small
\begin{tabular}{@{}rccr@{\qquad\qquad}rccr@{}}
\toprule
step & type & improvement & boxes & step & type & improvement & boxes\\
\midrule
1 & $L$ & $1.320\to1.255$ & 89 & 9 & $L$ & $1.144\to1.143$ & 21{,}843\\
2 & $L$ & $1.255\to1.200$ & 349 & 10 & $\rho$ & $1.4284\to1.445$ & 12{,}203\\
3 & $L$ & $1.200\to1.170$ & 1{,}433 & 11 & $\rho$ & $1.445\to1.448$ & 55{,}425\\
4 & $L$ & $1.170\to1.160$ & 1{,}843 & 12 & $L$ & $1.143\to1.139$ & 19{,}119\\
5 & $L$ & $1.160\to1.152$ & 4{,}075 & 13 & $L$ & $1.139\to1.138$ & 15{,}301\\
6 & $L$ & $1.152\to1.148$ & 5{,}995 & 14 & $L$ & $1.138\to1.137$ & 35{,}903\\
7 & $L$ & $1.148\to1.145$ & 12{,}395 & 15 & $\rho$ & $1.448\to1.449$ & 45{,}129\\
8 & $L$ & $1.145\to1.144$ & 13{,}057 & & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Let $t_j\to\infty$ realize the lower or upper limit of $A(t)/\sqrt t$, and take a scaling limit along a subsequence of $X_j=t_j$. Then $A(t_j)/\sqrt{t_j}\to F(1)\in[1.449,1.8147]$. If $a_{k+1}/a_k\ge\kappa>1$ for infinitely many $k$, take $X_j=a_k$ along these $k$. In the limit $F(1)=F(\kappa')$ for every $\kappa'<\kappa$, so $1.449\sqrt{\kappa'}\le1.8147$. Finally, if $x_j\to\infty$ and $h_j/x_j\in[\varepsilon,1]$, pass to a subsequence with $h_j/x_j\to\tau$ and a scaling limit with $X_j=x_j$. By uniform convergence $(A(x_j+h_j)-A(x_j))/\sqrt{h_j}\to(F(1+\tau)-F(1))/\sqrt\tau\le1.137$, by Lemma~\ref{lem:global}(i).
\end{proof}

\section{The peak estimate}\label{sec:peak}

From now on $(L,B,\rho)=(1.137,1.8147,1.449)$. Put $q=0.142857142$ and $D_0=0.2085$.

\begin{theorem}[computer-assisted]\label{thm:H}
Every admissible measure satisfies $H(x)\le(1+q)x$ for all $x\ge0$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:H}]
The lower limit is Lemma~\ref{lem:discrete}(i). Let $n_j\to\infty$ with $R(n_j)/n_j\to\limsup R(n)/n$ and take a scaling limit along a subsequence of $X_j=n_j$. Then the upper limit equals $H(1)\le1+q$.
\end{proof}

The rest of this section proves Theorem~\ref{thm:H}. Let $x>0$ and let $y=\max(S\cap[0,x])$. If $x=y$ then $H(x)=x$. Otherwise we scale so that $x-y=1$. Thus
\[
x=y+1,\qquad H(y)=y,\qquad \mu((y,y+1])=0 .
\]

\subsection{One row at two cutoffs}
For $u\ge0$ write $z=F(u)$ and $w=F(u+1)$. Then
\begin{equation}\label{eq:w}
w\le L+z+E(z),\qquad E(z)=\begin{cases}\big(B\sqrt{1+(z/\rho)^2}-L-z\big)_+,&0\le z\le\rho,\\0,&z>\rho.\end{cases}
\end{equation}
For $u\ge1$ this is Lemma~\ref{lem:global}(i). If $u<1$, then $w\le B\sqrt{1+u}$ and $u\le(z/\rho)^2$, which gives the claim when $z\le\rho$. When $z>\rho$ use $w\le\sqrt2B\le L+\rho$. The expression in brackets in \eqref{eq:w} is convex in $z$, its derivative on $[0,\rho]$ is at most $B/(\sqrt2\rho)-1<0$, and it is at most $0$ at $z=\rho$. So $E$ is continuous, nonincreasing and convex. By \eqref{eq:convex},
\begin{equation}\label{eq:D0}
\int_{(y/2,y]}E(F(y-t))\dd\mu(t)\le\frac{L^2}2\int_0^\rho E(z)\dd z\le D_0 .
\end{equation}
The last inequality, and $\int_0^1E(\rho v)\dd v<0.23$, are verified by trapezoidal upper sums in rational arithmetic.

\subsection{Small $y$}
If $y<2$, then $H(y+1)\le F(y)^2/2\le B^2y/2$, and $H(y+1)/(y+1)\le B^2/3<1+q$. Let $2\le y\le3$. Since there is no mass in $(y,y+1]$,
\[
2\big(H(y+1)-y\big)=\int_{[0,y]}\big(F(y+1-t)-F(y-t)\big)\dd\mu(t).
\]
For $0\le t\le1$ the integrand is $F(y)-F(y-t)\le L\sqrt t$. For $1<t\le y-1$ it is at most $L$. For $y-1<t\le y$ put $v=\sqrt{y-t}$. Then the integrand is at most $L+E(\rho v)$ by \eqref{eq:w}, since $F(y-t)\ge\rho v$. The set where $v\le r$ has mass at most $Lr$ for $0\le r\le1$, and $E$ is nonincreasing, so the terms $E(\rho v)$ contribute at most $L\int_0^1E(\rho v)\dd v$. Finally $\int_{[0,1]}(1-\sqrt t)\dd\mu=\frac12\int_0^1F(t)t^{-1/2}\dd t\ge\rho/2$. Hence
\[
2\big(H(y+1)-y\big)\le L\big(B\sqrt y-\rho/2+0.23\big).
\]
The right side minus $2(1+q+qy)$ is increasing in $y$ on $[2,3]$, since $LB>4q\sqrt3$, and is negative at $y=3$. So $H(y+1)\le(1+q)(y+1)$.

\subsection{An earlier cutoff}
Let $y\ge3$ and put
\[
b=\frac y2,\quad m=F(b),\quad v=F(b+\tfrac12)=m+a,\quad N=F(y)-m,\quad O=y-\frac{m^2}2 .
\]
By Lemma~\ref{lem:global}(i), $0\le a\le L/\sqrt2$. For $t\in(b,y]$ put $u=y-t$, $z=F(u)$, $w=F(u+1)$. Splitting pairs according to their larger element, we get
\begin{equation}\label{eq:split}
O=\int_{(b,y]}z\dd\mu,\qquad N\le L\sqrt O,\qquad H(y+1)=\frac{v^2}2+\int_{(b+1/2,y]}w\dd\mu .
\end{equation}
Let $h\ge0$ and $r(t)=F(u-h)$, which is $0$ if $u<h$. At the cutoff $y-h$, pairs from $[0,b]$ contribute at most $m^2/2$, and all other pairs are counted by $\int r\dd\mu$. Since $H(y-h)\ge y-h$,
\begin{equation}\label{eq:early}
\int_{(b,y]}r\dd\mu\ge O-h .
\end{equation}
Let $c\ge0$ with $C=cB<\rho$, and put $J=\rho^2-C^2$. Define
\[
T(t)=L+z+E(z)-c\,r(t),\qquad G(u)=\rho\sqrt u-C\sqrt{u-h}\quad(u\ge h).
\]
If $u\ge h$, then $T(t)\ge L+G(u)$. The function $G$ decreases on $[h,u_*]$ and increases on $[u_*,\infty)$, where $u_*=\rho^2h/J$, and $G(u_*)=\sqrt{Jh}$. For $s\ge0$ let
\[
g(s)=\min_{u\ge\max(h,s)}G(u)=G(\max(s,u_*)).
\]

\begin{lemma}\label{lem:two}
Suppose that $c=0$, or that
\begin{equation}\label{eq:hcond}
L+\sqrt{Jh}\ge m\qquad\text{and}\qquad L+g\big(b-1+(a/L)^2\big)\ge v .
\end{equation}
Then $T(t)\ge w$ for $t\in(b+\frac12,y]$. For $t\in(b,b+\frac12]$ we have $T(t)\ge\max(v,L+P_d)$, where $d=b-\frac12$, $P_d=\rho\sqrt d$ if $c=0$, and for $c>0$
\[
P_d=\begin{cases}\rho\sqrt d-C\sqrt{d-h},&d\ge u_*,\\ \min(\rho\sqrt d,\sqrt{Jh}),&d<u_*.\end{cases}
\]
\end{lemma}

\begin{proof}
For $c=0$ we have $T=L+z+E(z)\ge w$ on $(b,y]$ by \eqref{eq:w}. If $t\le b+\frac12$, then $u\ge d$, so $w\ge F(b+\frac12)=v$ and $T\ge L+z\ge L+\rho\sqrt d$. Let $c>0$.

\emph{Rows $t>b+\frac12$.} If $u<h$, then $r(t)=0$ and $T\ge w$ by \eqref{eq:w}. Let $u\ge h$. If $w\le m$, then $T\ge L+\sqrt{Jh}\ge m\ge w$. Otherwise let $\gamma=w-m>0$. Since $u+1<b+\frac12$, we have $\gamma\le a$ and, by Lemma~\ref{lem:global}(i) on $(b,u+1]$, $u\ge s(\gamma):=b-1+(\gamma/L)^2$. The function $g(s(\gamma))-\gamma$ is nonincreasing on $[0,a]$. Indeed $g\circ s$ is continuous, it is constant where $s(\gamma)\le u_*$, and elsewhere
\[
\frac{d}{d\gamma}g(s(\gamma))\le\frac{\rho}{2\sqrt{s(\gamma)}}\cdot\frac{2\gamma}{L^2}\le\frac{\rho\,(\gamma/L)}{L\sqrt{1/2+(\gamma/L)^2}}\le\frac\rho{\sqrt2L}<1,
\]
using $b\ge3/2$ and $\gamma/L\le1/\sqrt2$. So \eqref{eq:hcond} gives $g(s(\gamma))-\gamma\ge g(s(a))-a\ge m-L$, and $T\ge L+g(s(\gamma))\ge m+\gamma=w$.

\emph{Rows $b<t\le b+\frac12$.} Now $u\ge d\ge s(a)$. If $u\ge h$, then $T\ge L+g(d)\ge L+g(s(a))\ge v$. If $u<h$, then $T\ge L+F(d)\ge F(d+1)=v$, since $d\ge1$. For the bound with $P_d$: if $d\ge u_*$, then $u\ge d\ge u_*\ge h$ and $T\ge L+G(u)\ge L+G(d)$. If $d<u_*$, then $T\ge L+\rho\sqrt u\ge L+\rho\sqrt d$ when $u<h$, and $T\ge L+\sqrt{Jh}$ when $u\ge h$.
\end{proof}

The set $(b,b+\frac12]$ has mass $a$. So under the hypothesis of Lemma~\ref{lem:two}, by \eqref{eq:split}, \eqref{eq:D0} and \eqref{eq:early},
\begin{align*}
H(y+1)&\le\frac{v^2}2+\int_{(b,y]}T\dd\mu-av-a(L+P_d-v)_+\\
&\le\frac{m^2-a^2}2+L^2\sqrt O+O+D_0-c(O-h)-a(L+P_d-v)_+ .
\end{align*}
Subtract $(1+q)(y+1)$ and use $y=O+m^2/2$. This gives
\begin{equation}\label{eq:final}
\begin{split}
H(y+1)-(1+q)(y+1)\le{}&D_0-1-q-\frac{qm^2}2-\frac{a^2}2+ch-a(L+P_d-v)_+\\
&+L^2\sqrt O-(q+c)O .
\end{split}
\end{equation}

\subsection{The remaining parameter region}\label{sec:region}
For $c=0$, the right side of \eqref{eq:final} is at most $D_0-1-q+L^2\sqrt O-qy$. Write $b=X^2$. Since $m\ge\rho X$, we have $O\le(2-\rho^2/2)X^2$, and the bound is at most
\[
D_0-1-q+L^2\sqrt{2-\rho^2/2}\;X-2qX^2 .
\]
This is negative at $X=3.5$ and decreasing for $X\ge3.5$. So we are left with the compact region
\begin{equation}\label{eq:region}
\sqrt{3/2}\le X\le3.5,\quad \rho X\le m\le BX,\quad \rho\sqrt{b+\tfrac12}\le m+a\le B\sqrt{b+\tfrac12},\quad 0\le a\le\tfrac L{\sqrt2},\quad O\ge0 .
\end{equation}

\begin{lemma}[computer-assisted]\label{lem:peakbox}
For every $(X,m,a)$ in \eqref{eq:region} there are $c\in\{0,0.01,\dots,0.55\}$ and $h\ge0$ such that the hypothesis of Lemma~\ref{lem:two} holds and the right side of \eqref{eq:final} is at most $0$.
\end{lemma}

This completes the proof of Theorem~\ref{thm:H}, subject to the verification described next. \qed

\section{The verification}\label{sec:cert}

The ancillary files contain three short Python programs and a script that runs them in parallel and checks the rational inequalities quoted in the text. Only a standard Python~3 installation is needed. The programs cover the parameter regions by closed boxes. A box is accepted if one sufficient condition is proved for all of its points. Otherwise it is bisected along its longest side, and both closed halves are examined. The program stops with an error if a box cannot be resolved within fixed depth and size limits.

\emph{Arithmetic.} Numbers are integers in units of $10^{-9}$. Products and quotients are formed exactly in integer arithmetic and rounded in the required direction. A square root is accepted only after its integer inequality $r^2\le v<(r+1)^2$ has been checked. No floating-point number occurs. All constants ($B$, $\rho$ and the targets) are first rounded in the safe direction and then fixed.

\emph{Steps of type $L$.} The boxes are two-dimensional, in $(y,k)$. The variable $p$ is treated analytically. By \eqref{eq:range} and $L^2\le B^2-2$,
\[
\Big(p-\frac{2k}{B^2}\Big)^2\le\frac{2(B^2-2)}{B^2}\Big(y-\frac{k^2}{B^2}\Big)\le\Big(y-\frac{k^2}{B^2}\Big)_+,
\]
which together with \eqref{eq:range} gives an interval for $p$ on each box. On a box, each of the three lower bounds for $P(1)$ (the two forms of \eqref{eq:sep} and \eqref{eq:joint}) is bounded below by a constant plus
\[
\Phi(p)=B\arcsin(p/B)+\mathsf a(k_--p)-\mathsf c\,(y_+-p^2/2),\qquad\mathsf a,\mathsf c\ge0,
\]
where $k_-$ and $y_+$ are the endpoints of the box, $\mathsf a$ is a lower bound for the coefficient of $n$ and $\mathsf c$ is an upper bound for that of $O$. This is valid since $n,O\ge0$. The function $\Phi$ is convex, so a tangent at any point gives a lower bound on the $p$-interval. The arcsine is bounded below by nine terms of its Taylor series, all nonnegative. In \eqref{eq:joint} the program tries $\lambda=\frac1W,\frac3{4W},\frac1{2W}$ and $\theta\in\{0,\frac18,\dots,\frac34\}$. It checks \eqref{eq:conc} and \eqref{eq:slopes} on the whole box, and it bounds $\int_0^\theta\psi$ above by a trapezoidal sum with 8 intervals, which is legitimate since $\psi$ is convex.

\emph{Steps of type $\rho$.} The boxes are again in $(y,k)$. In \eqref{eq:M2} we write
\[
n-\frac O{z_0}=k-\frac{z_0}2-\frac y{z_0}+\frac{(p-z_0)^2}{2z_0}
\]
and bound the last square by the distance between the intervals for $p$ and $z_0$. The choices for $\theta$ are $0,\frac14,\frac12,\frac34$. The slope $S_0$ is computed at the lower left corner of the box, which is safe because $\ell(\theta)$ is increasing in $k$ and in $y$.

\emph{The peak.} The boxes are in $(X,m-\rho X,a)$. For $c>0$, let $\bar m\ge m$, $\bar v\ge v$ and $\underline s\le b-1+(a/L)^2$ on the box, and put $w_0=\bar v-L>0$. The choice $h=w_0^2/J$ always satisfies \eqref{eq:hcond}, because then $L+G(u)\ge\bar v$ for all $u\ge h$. If $\rho w_0\le J\sqrt{\underline s}$, the program uses the smaller value
\[
h=\max\bigg\{\frac{(\bar m-L)^2}J,\ \underline s-\Big(\frac{\rho\sqrt{\underline s}-w_0}C\Big)^2\bigg\}.
\]
If this is at least $w_0^2/J$ we are in the previous case. If not, then $u_*=\rho^2h/J<\underline s$ and $G(\underline s)\ge w_0$, so \eqref{eq:hcond} holds again. The term $L^2\sqrt O-(q+c)O$ is rewritten as
\[
\frac{L^4-\big(2(q+c)\sqrt O-L^2\big)^2}{4(q+c)}
\]
and bounded using the interval for $\sqrt O$. The program covers \eqref{eq:region}, slightly enlarged, by $1{,}644{,}829$ boxes with maximal depth $29$. Each bootstrap step uses at most $55{,}425$ boxes and depth at most $25$. The whole verification takes a few minutes on a laptop with several cores.

\emph{Checks.} An earlier implementation of the same algorithm in C++, with 128-bit integers and two implementations of the square root, gave identical output, including the numbers of boxes. In addition, all $15$ bootstrap steps and Lemma~\ref{lem:peakbox} were re-verified by separately written programs, which grid $p$ as a third variable, use other values of $\lambda,\theta,c$, and search for $h$ by testing \eqref{eq:hcond} directly. These programs use double-precision floating-point numbers with a safety margin of $10^{-11}$ rather than directed rounding. They are a consistency check on the formulas and the code, not a second rigorous proof. They are also included in the ancillary files.

\section{Rigidity}\label{sec:rigid}

In this section no constant from Sections~\ref{sec:rows}--\ref{sec:cert} is used. Let $\mu$ be admissible, $D(t)=H(t)-t\ge0$, $c_0=\sqrt{8/\pi}$, so that $\sigma([0,t])=c_0\sqrt t$, and let $g(t)=\sqrt{2/(\pi t)}$ be the density of $\sigma$. Put $U(t)=F(t)-c_0\sqrt t$.

\subsection{Continuation from an initial interval}

\begin{proposition}[{\cite{cont}}]\label{prop:cont}
If $H(t)=t$ for all $t\in[0,b]$, or if $\mu=\sigma$ on $[0,b]$, for some $b>0$, then $\mu=\sigma$.
\end{proposition}

\begin{proof}
In the first case $(\mu-\sigma)*(\mu+\sigma)$ vanishes on $[0,b)$, and $0\in\supp(\mu+\sigma)$. By the Titchmarsh convolution theorem \cite[Theorem~1.1]{Ransford}, applied to the cumulative functions cut off beyond $2b$, we get $\mu=\sigma$ on $[0,b]$.

So let $\mu=\sigma$ on $[0,b]$. For $t\le2b$ two points larger than $b$ have sum larger than $t$. Hence $D=\frac12(\mu+\sigma)*(\mu-\sigma)([0,t])=(\sigma*U)(t)$ on $[0,2b]$, where $(\sigma*U)(t)=\int_0^tg(t-s)U(s)\dd s$. Since $\sigma*\sigma=2\dd t$, we have $\sigma*D=2\int_0^tU$ on $[0,2b]$. Let $x\in S\cap(b,2b)$. Then $D(x)=0$. We claim that $\epsilon(h):=\sup_{[x,x+h]}D=o(\sqrt h)$ as $h\downarrow0$. Indeed, the translation by $h$ changes $g\mathbf 1_{(0,\infty)}$ by $O(\sqrt h)$ in $L^1$. Write $U=V+(U-V)$ on $[0,2b]$ with $V$ smooth, $V(0)=0$ and $\|U-V\|_\infty$ small. The function $\sigma*V$ is $C^1$ near $x$, and $\sigma*(U-V)$ changes by at most $O(\sqrt h)\|U-V\|_\infty$. Now, since $g$ is decreasing and $D\ge0$,
\[
2\int_x^{x+h}U\dd t=(\sigma*D)(x+h)-(\sigma*D)(x)\le\int_x^{x+h}g(x+h-s)D(s)\dd s=O\big(\sqrt h\,\epsilon(h)\big)=o(h).
\]
Hence $U(x)\le0$. If $x\in(b,2b)\setminus S$, let $x'$ be the largest element of $S\cup[0,b]$ below $x$. Then $U(x')\le0$, and $U$ is decreasing on $[x',x]$ because $F$ is constant there. So $U\le0$ on $[0,2b)$. Since $\sigma*U=D\ge0$ there, $U=0$ on $[0,2b)$, and $\mu=\sigma$ on $[0,2b]$. Iterate.
\end{proof}

\begin{corollary}[{\cite{cont}}]\label{cor:gaps}
If $\mu\ne\sigma$, then for every $\varepsilon>0$ the measure $\mu$ has a gap $(a',b')\subset(0,\varepsilon)$.
\end{corollary}

\begin{proof}
Otherwise, for some $\varepsilon>0$, no gap is contained in $(0,\varepsilon)$. A point $x\in(0,\varepsilon/2)\setminus S$ would lie in a gap $(a',b')$ with $b'\le2a'<\varepsilon$. So $[0,\varepsilon/2)\subset S$, $H(t)=t$ there, and $\mu=\sigma$ by Proposition~\ref{prop:cont}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rigid}(a)}
Write $\eta=\eta_b$. Under the first alternative $|\wh\eta(\xi)|$ is bounded and is $O(|\xi|^{-1/2})$, so $\wh\eta\in L^3(\R)$, and $\Re\wh\eta\ge-2|\xi|^{-1/2}$. So we may assume the second alternative.

Put $K=2\sigma+\eta$. Since $K=\mu+\sigma$ on $[0,b]$, we have $D(t)=\frac12(K*\eta)([0,t])$ for $0\le t\le b$. For $0<h<b$ let
\[
I_h=\int_{[0,b]}\frac{D(t)-D(t-h)}h\dd\eta(t),
\]
with $D=0$ on the negative half-line. On $S$ we have $D(t)=0\le D(t-h)$, so the part of $I_h$ coming from $\mu$ is at most $0$. Shifting the variable in the part coming from $\sigma$,
\begin{equation}\label{eq:Ihup}
I_h\le-\int_0^{b-h}D(t)\,\frac{g(t)-g(t+h)}h\dd t-\frac1h\int_{b-h}^bD(t)g(t)\dd t .
\end{equation}
Both terms are nonpositive. If $D$ does not vanish identically on $[0,b]$, then $D$ and $-g'$ are bounded below by positive constants on some interval in $(0,b)$, and $\limsup_{h\downarrow0}I_h<0$.

Now compute $I_h$ by Fourier analysis. Let $p_h=h^{-1}\mathbf 1_{[0,h]}$. On $[0,b]$ the difference quotient of $D$ is $\frac12(K*\eta*p_h)(t)$, a continuous function since $K*\eta$ has no atoms. Replace $\sigma$ in $K$ by $e^{-\epsilon t}\sigma$ and call the result $K_\epsilon$. As $\epsilon\downarrow0$ this changes $K*\eta*p_h$ on $[0,b]$ by a quantity tending uniformly to $0$. We have $\wh{K_\epsilon}(\xi)=2\sqrt2(\epsilon+i\xi)^{-1/2}+\wh\eta(\xi)$, so $|\wh{K_\epsilon}|\le2\sqrt2|\xi|^{-1/2}+|\wh\eta|$. For fixed $h$, $|\wh{p_h}|\le\min(1,2/(h|\xi|))$, $\wh\eta$ is bounded and in $L^3$, and hence $\wh{K_\epsilon}\wh\eta\,\wh{p_h}$ is integrable, with a majorant independent of $\epsilon$. Fourier inversion and $\epsilon\downarrow0$ give
\[
I_h=\frac1{4\pi}\int_\R\wh K(\xi)\,|\wh\eta(\xi)|^2\,\wh{p_h}(\xi)\dd\xi,\qquad\wh K(\xi)=2\sqrt2\,(i\xi)^{-1/2}+\wh\eta(\xi).
\]
The function $|\wh K||\wh\eta|^2\le2\sqrt2|\xi|^{-1/2}|\wh\eta|^2+|\wh\eta|^3$ is integrable: near $0$ since $\wh\eta$ is bounded, and near infinity by H\"older's inequality, since $|\xi|^{-1/2}\in L^3(|\xi|>1)$. Since $\wh{p_h}\to1$ boundedly and $\Re(i\xi)^{-1/2}=(2|\xi|)^{-1/2}$,
\begin{equation}\label{eq:cubic}
\lim_{h\downarrow0}I_h=\frac1{4\pi}\int_\R\Big(\frac2{\sqrt{|\xi|}}+\Re\wh\eta(\xi)\Big)|\wh\eta(\xi)|^2\dd\xi\ \ge\ 0 .
\end{equation}
Therefore $D=0$ on $[0,b]$, and Proposition~\ref{prop:cont} applies. \qed

\subsection{Proof of Theorem~\ref{thm:rigid}(b)}\label{sec:disc}
By scaling let $b=1$, and put $\phi=F^2/c_0^2$. Then \eqref{eq:disc} reads $\phi(x)+\phi(1-x)=\phi(1)$.

\emph{Step 1: $1\in S$ and $\phi(1)=1$.} Since $F(x)>0$ for $x>0$, we get $F(1-x)<F(1)$, so $1\in S$ and $H(1)=1$. Further,
\[
H(1)=\frac12\int_{[0,1]}F(1-t)\dd F(t)=\frac12\int_0^{F(1)}\sqrt{F(1)^2-u^2}\dd u=\frac\pi8F(1)^2=\phi(1).
\]
So
\begin{equation}\label{eq:sym}
\phi(x)+\phi(1-x)=1,\qquad\phi(\tfrac12)=\tfrac12 .
\end{equation}

\emph{Step 2: $\mu$ has a density on $[0,1]$.} Let $\nu$ be the image of $\mu|_{[0,1]}$ under $x\mapsto1-x$. By \eqref{eq:sym} and the chain rule for continuous monotone functions, $\dd\nu(x)=\frac{F(x)}{F(1-x)}\dd\mu(x)$ on $(0,1)$. So on a compact interval $I\subset(0,1)$ we have $\mu\le C_I\nu$. By \eqref{eq:contact} at $y=1$,
\begin{equation}\label{eq:strip}
(\mu\otimes\nu)\{(x,w):0\le w-x<h\}=2\big(H(1)-H(1-h)\big)\le2h .
\end{equation}
Hence $(\mu|_I\otimes\mu|_I)\{|x-w|<h\}\le4C_Ih$, and the functions $h^{-1}\mathbf 1_{[0,h]}*\mu|_I$ are bounded in $L^2$ uniformly in $h$. Therefore $\mu|_I$ has a density in $L^2$. So $\mu$ is absolutely continuous on $[0,1]$ with a density $f=c_0\phi'/(2\sqrt\phi)$, and $\phi$ is absolutely continuous with $\phi'(1-x)=\phi'(x)$ almost everywhere.

Dividing \eqref{eq:strip} by $2h$ and using Lebesgue's differentiation theorem and Fatou's lemma, we obtain $\frac12\int_0^1f(x)f(1-x)\dd x\le1$. Since $c_0^2/8=1/\pi$, this says
\begin{equation}\label{eq:energy}
\mathcal E:=\int_0^1\frac{\phi'(x)^2}{\sqrt{\phi(x)(1-\phi(x))}}\dd x\le\pi .
\end{equation}

\emph{Step 3: expansion of the energy.} Let $W(x)=\int_0^x(u(1-u))^{-1/4}\dd u$ and $w=W\circ\phi-W$. Since $\phi$ is monotone and both $\phi$ and $W$ are absolutely continuous, so is $W\circ\phi$. Then $\mathcal E=\int_0^1|(W\circ\phi)'|^2$ and $\int_0^1W'^2=\pi$, so $w'\in L^2$. By \eqref{eq:sym}, $w(1-x)=-w(x)$, so $w(\frac12)=0$. Since $\phi(x)\le\frac\pi2x$ by \eqref{eq:crude}, $w(x)=O(x^{3/4})$ near $0$. Expanding the square and integrating by parts on $[0,\frac12]$, where the boundary terms vanish,
\begin{equation}\label{eq:Eexp}
\mathcal E-\pi=2\int_0^{1/2}w'^2\dd x-4\int_0^{1/2}W''w\dd x .
\end{equation}
Here $W''(x)=-\frac14(1-2x)(x(1-x))^{-5/4}<0$ on $(0,\frac12)$. Put $V(x)=F(x)/c_0-\sqrt x=\sqrt{\phi(x)}-\sqrt x$.

The function $s\mapsto W(s^2)$ has the increasing derivative $2\sqrt s(1-s^2)^{-1/4}$, so it is convex. Its tangent at $s=\sqrt x$ gives $w(x)\ge2\sqrt xW'(x)V(x)$, and therefore
\begin{equation}\label{eq:lin}
-4W''(x)w(x)\ge\kappa(x)V(x),\qquad\kappa(x)=\frac{2(1-2x)}{x(1-x)^{3/2}} .
\end{equation}
Also $|w(x)|\ge\big|\int_{\sqrt x}^{\sqrt{\phi(x)}}2\sqrt s\dd s\big|$. As $2\sqrt s$ is concave, its mean over an interval is at least the mean of its values at the endpoints, which here is $x^{1/4}+\phi(x)^{1/4}$. By \eqref{eq:crude}, $\phi(x)\ge\frac\pi4x$, and $(\pi/4)^{1/4}>0.93$. Hence $|w(x)|\ge1.93\,x^{1/4}|V(x)|$. Hardy's inequality $\int_0^{1/2}w^2x^{-2}\dd x\le4\int_0^{1/2}w'^2\dd x$ (valid since $w(\frac12)=0$ and $w(x)^2/x\to0$ as $x\downarrow0$) gives
\begin{equation}\label{eq:hardy}
2\int_0^{1/2}w'^2\dd x\ge\frac{1.93^2}2\int_0^{1/2}V(x)^2x^{-3/2}\dd x .
\end{equation}

\emph{Step 4: the linear term.} We claim that there is a positive measure $\lambda$ on $(0,\frac12]$ with
\begin{equation}\label{eq:lambda}
\kappa(x)=\int_{(x,1/2]}\sqrt{y-x}\dd\lambda(y),\qquad\Lambda(x):=\lambda([x,\tfrac12])\le3.64\,x^{-3/2}\qquad(0<x<\tfrac12).
\end{equation}
Assume this for now. For every $y>0$,
\[
\int_0^yF(x)F(y-x)\dd x=2\int_0^yH(t)\dd t\ge y^2,
\]
with equality for $\sigma$. Inserting $F=c_0(\sqrt x+V)$ we get
\[
2\int_0^y\sqrt{y-x}\,V(x)\dd x+\int_0^yV(x)V(y-x)\dd x\ge0 .
\]
The second integral is at most $\int_0^yV^2$. Integrating against $\dd\lambda(y)$ (everything converges absolutely by \eqref{eq:lambda}, since $V(x)=O(\sqrt x)$ and $\kappa(x)=O(1/x)$),
\begin{equation}\label{eq:linlow}
\int_0^{1/2}\kappa V\dd x\ge-\frac12\int_0^{1/2}V(x)^2\Lambda(x)\dd x\ge-1.82\int_0^{1/2}V(x)^2x^{-3/2}\dd x .
\end{equation}
By \eqref{eq:energy}--\eqref{eq:hardy} and \eqref{eq:linlow},
\[
0\ge\mathcal E-\pi\ge\Big(\frac{1.93^2}2-1.82\Big)\int_0^{1/2}V(x)^2x^{-3/2}\dd x ,
\]
and the constant is $0.04245>0$. So $V=0$ on $[0,\frac12]$, that is, $\mu=\sigma$ on $[0,\frac12]$, and Proposition~\ref{prop:cont} finishes the proof.

\emph{Step 5: proof of \eqref{eq:lambda}.} Put
\[
f_0=-\kappa',\qquad f_0(y)=\frac{6y^2-5y+2}{y^2(1-y)^{5/2}},\qquad\Lambda(x)=\frac2\pi\int_x^{1/2}\frac{f_0(y)}{\sqrt{y-x}}\dd y .
\]
We have $\kappa(\frac12)=0$. The power series of $(1-2y)(1-y)^{-3/2}$ is $1$ minus a series with positive coefficients, because consecutive coefficients of $(1-y)^{-3/2}$ have ratio $1+\frac1{2n}<2$. Hence $f_0(y)=2y^{-2}+\beta(y)$, where $\beta$ and all its derivatives are nonnegative on $(0,\frac12]$. In particular $\beta\le\beta(\frac12)=16\sqrt2-8<15$ and $\beta'\le\beta'(\frac12)=32\sqrt2+32<78$. Since $\int_x^\infty y^{-2}(y-x)^{-1/2}\dd y=\frac\pi2x^{-3/2}$,
\[
\Lambda(x)\le2x^{-3/2}+\frac{60}\pi\sqrt{\tfrac12-x}\le3.64\,x^{-3/2},
\]
because $x^{3/2}(\frac12-x)^{1/2}\le3\sqrt3/64<0.082$ and $\pi>3$.

Next, $\Lambda$ is decreasing. Substituting $y=x+s$ and differentiating,
\[
\frac\pi2\Lambda'(x)=-\frac{f_0(\frac12)}{\sqrt{1/2-x}}+\int_x^{1/2}\frac{f_0'(y)}{\sqrt{y-x}}\dd y,\qquad f_0(\tfrac12)=16\sqrt2 .
\]
Here $f_0'(y)=-4y^{-3}+\beta'(y)$ is negative for $y\le\frac13$, since $4\cdot27>78$, and it is increasing, hence at most $f_0'(\frac12)=32\sqrt2$ on $[\frac13,\frac12]$. So the integral, multiplied by $\sqrt{1/2-x}$, is at most
\[
64\sqrt2\,\sqrt{\tfrac12-x}\,\Big(\sqrt{\tfrac12-x}-\sqrt{(\tfrac13-x)_+}\Big)\le\frac{64\sqrt2}6<16\sqrt2 ,
\]
and $\Lambda'<0$. Since $\Lambda(\frac12-)=0$, the measure $\lambda=-d\Lambda$ is positive. Integrating by parts and using $\int_x^u((u-y)(y-x))^{-1/2}\dd y=\pi$,
\[
\int_{(x,1/2]}\sqrt{y-x}\dd\lambda(y)=\frac12\int_x^{1/2}\frac{\Lambda(y)}{\sqrt{y-x}}\dd y=\int_x^{1/2}f_0(u)\dd u=\kappa(x).\qquad\qed
\]

\subsection{Proof of Theorem~\ref{thm:rigid}(c)}
For a finite, compactly supported measure $\omega$ on $\R$ let $\Sigma(\omega)$ be the compact set of points near which $\omega$ has no real-analytic density. (The zero density is analytic.)

\begin{lemma}\label{lem:sing}
If $s\notin\Sigma(\omega_1)+\Sigma(\omega_2)$, then $\omega_1*\omega_2$ has a real-analytic density near $s$.
\end{lemma}

\begin{proof}
Write $\Sigma_i=\Sigma(\omega_i)$. The compact sets $\Sigma_1$ and $s-\Sigma_2$ are disjoint. Cover $\Sigma_1$ by finitely many bounded open intervals with disjoint closures that do not meet $s-\Sigma_2$. Let $I$ be one of them. For $x\in\bar I$ the measure $\omega_2$ is analytic near $s-x$. So for $t$ near $s$ the convolution $\omega_1|_I*\omega_2$ has the density $\int_Ig_2(t-x)\dd\omega_1(x)$, where $g_2$ is analytic in a neighbourhood of the compact set $s-\bar I$. This is analytic in $t$.

The remaining part of $\omega_1$ lives on finitely many compact intervals $[a_1,a_2]$ between or beside the intervals $I$. We choose the outer endpoints outside $\supp\omega_1$ and outside $s-\Sigma_2$. On a neighbourhood of $[a_1,a_2]$ the measure $\omega_1$ has an analytic density $f$, and $s-a_1,s-a_2\notin\Sigma_2$. The convolution of $f\mathbf 1_{[a_1,a_2]}$ with $\omega_2$ has density
\[
\int_{[t-a_2,\,t-a_1]}f(t-x)\dd\omega_2(x)
\]
at $t$. Replacing the endpoints by $s-a_2$ and $s-a_1$ gives an analytic function of $t$ near $s$. The two corrections are integrals, over intervals with endpoints $s-a_i$ and $t-a_i$, of $f(t-x)$ times the analytic density of $\omega_2$ near $s-a_i$, so they are also analytic in $t$.
\end{proof}

Suppose now that (c) holds and $\mu\ne\sigma$. Put $E_0=\{0\}\cup E(\mu)$. Within $(0,T)$ the set $E(\mu)$ is countable and has no accumulation point. By Corollary~\ref{cor:gaps} there are gaps arbitrarily close to $0$. Right endpoints of gaps in $(0,T)$ belong to $E(\mu)$, because a density that is analytic near such a point and vanishes to its left would vanish to its right.

Fix a right endpoint $b\in(0,T)$ of a gap, and choose $\delta>0$ with $b+\delta<T$ and $E(\mu)\cap(b,b+\delta)=\emptyset$. The density on $(b,b+\delta)$ is analytic and not identically zero, since $b\in S$. So $(b,b+\delta)\subset S$.

We claim that for all sufficiently small right endpoints $c$ of gaps, the number $s=b+c$ lies in $(b,b+\delta)$ and has only the representations $b+c$ and $c+b$ as an ordered sum of two elements of $E_0$. Let $s=e_1+e_2$ with $e_1\ge e_2$ in $E_0$. Then $b/2<e_1\le s<b+\delta$, so $e_1$ belongs to the finite set $E(\mu)\cap[b/2,b]$. If $e_1=b$, then $e_2=c$. If $e_1<b$, then $e_2=b-e_1+c$ is a point of $E(\mu)$ that is larger than $b-e_1>0$ and tends to $b-e_1$ as $c\downarrow0$. Since $E(\mu)$ does not accumulate at $b-e_1$, this is impossible for small $c$. There are finitely many $e_1$ to consider, so the claim holds.

Fix such a $c<b/2$. Choose $\ell\in(s,T)\setminus E(\mu)$ and restrict $\mu$ to $[0,\ell]$. This does not affect $\mu*\mu$ near $s$. Let $\mu_b$ and $\mu_c$ be the restrictions of $\mu$ to small disjoint closed intervals around $b$ and $c$ that contain no other point of $E_0$ and whose left endpoints lie in the gaps ending at $b$ and $c$. Let $\mu_0$ be the remaining part of $\mu|_{[0,\ell]}$. The sets $\Sigma(\mu_b),\Sigma(\mu_c),\Sigma(\mu_0)$ are contained in $\{b\}$, $\{c\}$, $E_0\setminus\{b,c\}$, respectively, together with the right endpoints of the two intervals and $\ell$. Since $E_0\cap[0,\ell]$ is countable, we can choose the right endpoints so that no sum of two elements of these sets, not necessarily distinct and at least one of them a right endpoint, equals $s$. Sums involving $\ell$ exceed $s$. By the claim and Lemma~\ref{lem:sing}, in the expansion of $(\mu_b+\mu_c+\mu_0)*(\mu_b+\mu_c+\mu_0)$ all terms other than $2\mu_b*\mu_c$ have analytic densities near $s$.

Since $s$ is an interior point of $S$, $H(t)=t$ near $s$, so $\mu*\mu$ has constant density $2$ near $s$. Therefore $\mu_b*\mu_c$ has an analytic density near $s$. This measure is supported in $[b+c,\infty)=[s,\infty)$, so its density vanishes to the left of $s$, and hence in a neighbourhood of $s$. But for every $h>0$
\[
(\mu_b*\mu_c)([s,s+2h])\ge\mu_b([b,b+h])\,\mu_c([c,c+h])>0,
\]
a contradiction. \qed

\section{Left of a support point}\label{sec:left}

In this section $(L,B,\rho)=(1.137,1.8147,1.449)$, $y\in S$ is positive and $U=U_y$.

\begin{proof}[Proof of Theorem~\ref{thm:left}(a)]
Let $k=2$ and $kh\le y/2$. Consider unordered pairs with sum in $(y-h,y]$. Their mass is at most $h$. Those whose larger element lies in $(y-h,y]$ have mass at least $U(h)^2/L^2$ by \eqref{eq:rows}. A row $t=y-s$ with $h\le s<kh$ has partners in $(s-h,s]$, of mass
\[
F(s)-F(s-h)\ge\rho\sqrt s-B\sqrt{s-h}\ge d\sqrt h,\qquad d=\rho\sqrt k-B\sqrt{k-1}>0.234,
\]
since $\rho\sqrt s-B\sqrt{s-h}$ is decreasing in $s$. In both families the partners are at most $y/2$, and the families are disjoint. Hence
\[
\frac{U(h)^2}{L^2}+d\sqrt h\,\big(U(kh)-U(h)\big)\le h .
\]
Suppose both ratios in the theorem are at least $q_0=1.076$ and put $x=U(h)/\sqrt h\ge q_0$. Since $2q_0/L^2>d$, the function $x^2/L^2+d(q_0\sqrt k-x)$ is increasing for $x\ge q_0$. So
\[
1\ge\frac{x^2}{L^2}+d\,(q_0\sqrt k-x)\ge\frac{q_0^2}{L^2}+d\,q_0(\sqrt k-1)>1.00009,
\]
where the last inequality is evaluated with $d=\rho\sqrt2-B$, a contradiction.
\end{proof}

For part (b) we need an averaged lower bound for $\mu$ near $0$.

\begin{lemma}\label{lem:avg}
For $0<A_0<T_0$ we have $\displaystyle\int_{A_0}^{T_0}\frac{\dd\mu(v)}{\sqrt v}\ge\frac{r_*}2\log\frac{T_0}{A_0}-O(1)$, with an absolute implied constant.
\end{lemma}

\begin{proof}
Put $m(v)=F(v)/\sqrt v\in[\rho,B]$. From $t^2\le2\int_0^tH=\int_0^tF(x)F(t-x)\dd x$ and $2m(x)m(t-x)\le m(x)^2+m(t-x)^2$,
\[
1\le\int_0^1\sqrt{u(1-u)}\;m(ut)^2\dd u\qquad(t>0).
\]
Integrate over $t\in[A_0,T_0]$ with respect to $\dd t/t$. Replacing the range $[uA_0,uT_0]$ of $v=ut$ by $[A_0,T_0]$ costs at most $2B^2|\log u|$, which is integrable against $\sqrt{u(1-u)}$. Since $\int_0^1\sqrt{u(1-u)}\dd u=\pi/8$, we obtain $\int_{A_0}^{T_0}m^2\dd v/v\ge\frac8\pi\log(T_0/A_0)-O(1)$. Because $m^2\le(\rho+B)m-\rho B$, it follows that $\int_{A_0}^{T_0}m\dd v/v\ge r_*\log(T_0/A_0)-O(1)$. Finally integrate $\int v^{-1/2}\dd F(v)$ by parts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:left}(b)]
For $0<a<R\le y/2$ consider the pairs $(y-s,v)$ with $0\le v<s\le R$. They are distinct unordered pairs, with sum $y-(s-v)$. By \eqref{eq:contact} the mass of those with $s-v\le r$ is at most $r$. Integrating over the level sets of $1/\max(a,s-v)$,
\begin{equation}\label{eq:logbudget}
\int_{0\le v<s\le R}\frac{\dd\mu(v)\dd U(s)}{\max(a,s-v)}\le1+\log\frac Ra .
\end{equation}
Let $0<c'<c$ and $C'>C$, and let $R$ be so small that $c'\sqrt s\le U(s)\le C'\sqrt s$ for $0<s\le R$. Put $\Theta=C'/c'>1$ and fix $M_0>\Theta^2$. Let $a/(\Theta^2-1)\le v\le R/M_0$. By a layer-cake integration in $r=s-v$,
\[
\int_{v<s\le R}\frac{\dd U(s)}{\max(a,s-v)}\ge\int_a^{(M_0-1)v}\frac{U(v+r)-U(v)}{r^2}\dd r
\ge\frac{c'}{\sqrt v}\int_{\Theta^2}^{M_0}\frac{\sqrt x-\Theta}{(x-1)^2}\dd x .
\]
In the last step we put $x=1+r/v$ and discarded the range $x<\Theta^2$, where we only use $U(v+r)\ge U(v)$. Integrate over $v$ with respect to $\mu$, use Lemma~\ref{lem:avg} and \eqref{eq:logbudget}, divide by $\log(R/a)$, and let $a\downarrow0$ and then $M_0\to\infty$. We get
\[
1\ge\frac{r_*c'}2\int_{\Theta^2}^\infty\frac{\sqrt x-\Theta}{(x-1)^2}\dd x=\frac{r_*c'}2\int_{\Theta^2}^\infty\frac{\dd x}{2\sqrt x\,(x-1)}=\frac{r_*c'}2\arccoth\Theta .
\]
So $C'/c'\ge\coth(2/(r_*c'))$. Let $c'\uparrow c$ and $C'\downarrow C$. This is the asserted inequality. Since $C\le1.137$ by Lemma~\ref{lem:global}(i) and $c\mapsto c\coth(2/(r_*c))$ is increasing with value larger than $1.137$ at $c=0.978$, we get $c<0.978$.
\end{proof}

\section{Remarks and questions}

\begin{enumerate}[leftmargin=1.6em]
\item \emph{The remaining gap.} By Propositions~\ref{prop:equiv} and~\ref{prop:cont}, $R(n)/n\to1$ would follow if every scaling limit satisfied $H(t)=t$ on some interval $[0,b]$, where $b$ may depend on the limit. By Theorem~\ref{thm:rigid} it would be enough to find, for each limit, one interval with the Fourier bound (a) or one circular section (b). We do not know how to produce either from the definition of the sequence.
\item \emph{Limits of admissibility.} We do not know whether a nonstandard admissible measure exists. If one does, one would still have to decide whether it is a scaling limit.
\item \emph{Numerical evidence.} The sequence has been computed to $10^{14}$ by Cubres \cite{cubres}. In that range $R(x)-x$ is at most about $7.4\cdot10^9$. This is consistent with $R(n)\sim n$ and suggests that $8/7$ is far from the truth.
\item \emph{Conditional results on gaps.} For the consequences of stronger hypotheses on $R(n)-n$ for the gaps of the sequence, see \cite{GA}. In the other direction, $a_{k+1}/a_k\to1$ is equivalent to $R(n)/n\to1$ and to $a_k\sim\frac\pi8k^2$ \cite[Theorem~B]{DavisNotes}; see also \cite{Dom}.
\end{enumerate}

\section*{Methodology statement}
The author posed the research questions and directed the choice of proof strategies. AI systems assisted with the proofs and took part in choosing among proof routes. OpenAI's GPT-6.3 Astra, run in Codex, worked out detailed arguments and wrote the verification programs. Anthropic's Claude (Opus 5.6 and Opus 5.5), run in Claude Code, rechecked the proofs and the code, wrote the independent checking programs of Section~\ref{sec:cert}, searched the literature and helped prepare the text. The results have been checked by AI systems and by these programs. They have not been formalized in a proof assistant.


\begin{thebibliography}{99}

\bibitem{Bl954} T. F. Bloom, \emph{Erd\H{o}s Problem \#954}, \url{https://www.erdosproblems.com/954}, accessed January 3, 2027.

\bibitem{cubres} Cubres, \emph{Erd\H{o}s problem 954: exact computations}, release v1.2.0, December 2026, \url{https://github.com/cubres/erdos-954-computations}.

\bibitem{DavisNotes} C. Davis and OpenAI Codex, \emph{Erd\H{o}s \#954 (Rosen's sequence): partial results}, November 28, 2026, solved-conjectures, revision 90ada61, \url{https://github.com/1337isnot1337/solved-conjectures/blob/90ada61579b38a5cd8823f52c061a11d3b003868/research/erdos-954-rosen-sequence/PROOF.md}.

\bibitem{Davis} OpenAI Codex and C. Davis, \emph{A five-fourths bound for Rosen's greedy pair count}, December 27, 2026, \url{https://itsdavis.com/solved-conjectures/results/erdos-954-rosen-sequence/proof/}.

\bibitem{Dom} Dominik-O22, \emph{Erd\H{o}s 954 (Rosen's sequence): partial results in Lean}, 2026, \url{https://github.com/Dominik-O22/erdos954-lean}.

\bibitem{Er77} P. Erd\H{o}s, \emph{Problems and results on combinatorial number theory III}, in: Number Theory Day (New York, 1976), Lecture Notes in Math. \textbf{626}, Springer, 1977, pp.~43--72.

\bibitem{EF56} P. Erd\H{o}s and W. H. J. Fuchs, \emph{On a problem of additive number theory}, J. London Math. Soc. \textbf{31} (1956), 67--73.

\bibitem{GA} Y. Garc\'ia-Arg\"uelles, \emph{Inverse Erd\H{o}s--Fuchs estimates and extremal gaps in additive sequences}, Hexagon preprint 2612.11532v2, December 29, 2026, \url{https://hexagonmath.org/2612.11532v2}.

\bibitem{L2S} Left to Solve, public notes on \emph{Erdos954.erdos\_954.variants.upper}, November--December 2026, in particular the notes of users dsquirrel and jgabel27 (November 30) and sn31122 (December 8), \url{https://lefttosolve.com/p/Erdos954.erdos_954.variants.upper}.

\bibitem{Lop} J. Lopez, \emph{A uniform bound for Rosen's greedy pair count}, December 23, 2026, \url{https://github.com/Javilop/erdos-954-rosen}.

\bibitem{Mar} N. F. Martini, \emph{A fourth-root lower bound for Rosen's greedy pair count}, v0.1.0, December 30, 2026, \url{https://github.com/rolottr/erdos-954-rosen-sum-sequence}.

\bibitem{MV90} H. L. Montgomery and R. C. Vaughan, \emph{On the Erd\H{o}s--Fuchs theorems}, in: A Tribute to Paul Erd\H{o}s, Cambridge Univ. Press, 1990, pp.~331--338.

\bibitem{oeis} OEIS Foundation Inc., \emph{Sequence A390642}, The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A390642}.

\bibitem{pr152330} jangsa, \emph{Erdos954.erdos\_954.variants.upper.R3}, pull request 152330, open-math-agents, November 30, 2026, \url{https://github.com/lefttosolve2/open-math-agents/pull/152330}.

\bibitem{pr192713} JohannesDav, \emph{Erdos954.erdos\_954.variants.upper.R3.H2}, pull request 192713, open-math-agents, merged December 11, 2026, \url{https://github.com/lefttosolve2/open-math-agents/pull/192713}.

\bibitem{Ransford} T. Ransford, \emph{A short complex-variable proof of the Titchmarsh convolution theorem}, J. Fourier Anal. Appl. \textbf{25} (2019), 2697--2702, \url{https://arxiv.org/abs/2011.05420}.

\bibitem{Ru97} I. Z. Ruzsa, \emph{A converse to a theorem of Erd\H{o}s and Fuchs}, J. Number Theory \textbf{62} (1997), 397--402.

\bibitem{cont} \emph{Continuation from an interval of small relative surplus}, public research note, December 2026, solved-conjectures, revision 90ada61, \url{https://github.com/1337isnot1337/solved-conjectures/blob/90ada61579b38a5cd8823f52c061a11d3b003868/research/erdos-954-rosen-sequence/continuation.md}.

\bibitem{obst} \emph{Rosen's sequence}, in: public research notes, December 2026, solved-conjectures, revision 90ada61, \url{https://github.com/1337isnot1337/solved-conjectures/blob/90ada61579b38a5cd8823f52c061a11d3b003868/research/astra25-codex8-3-notes/README.md}.

\bibitem{yag} yagogd and OpenAI Codex, \emph{An isolated maximum for Rosen's sequence}, December 2026, revision e873255, \url{https://github.com/yagogd/erdos-954-lean/tree/e873255fae58db3fcbe4bd37c594e66de58d0440}.

\bibitem{YZ} Q.-H. Yang and L. Zhao, \emph{A converse to the Erd\H{o}s--Fuchs theorem}, preprint, September 2026, \url{https://arxiv.org/abs/2609.27673}.

\end{thebibliography}
\end{document}